\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage[
  backend=biber,
  style=alphabetic,
  sorting=nyt,
  maxnames=99,
  giveninits=true,
  doi=true,
  url=false,
  isbn=false,
  eprint=true
]{biblatex}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue,
  pdftitle={Strict robustness in supermodular games with many actions},
  pdfauthor={Ruixue Yuan and Zhenyu Sun}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\calP}{\mathcal P}
\newcommand{\br}{\operatorname{BR}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\bzero}{\mathbf 0}

\title{Strict robustness in supermodular games\\with many actions}
\author{Ruixue Yuan and Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\vspace{-1.8em}
\begin{abstract}
In finite supermodular games, maximizing a strict monotone potential implies strict robustness to incomplete information. We classify the action-set sizes for which the converse holds at every pure profile in every such game. Call a player active if the player has at least two actions. The converse holds universally exactly when at most one player is active, every player has at most three actions, or exactly two players are active and at least one is binary. Counterexamples of sizes~$4\times2\times2$ and~$3\times4$ cover all other cases. The two-player example persists on an open set of games with strictly increasing differences.

For arbitrary finite chains, a pure profile is strictly robust if and only if two finite linear systems, one for upward paths and one for downward paths, are both infeasible. Each system conditions a player's incentives on the entire list of actions that player visits. Pooling by individual transitions can conceal a profitable deviation.
\end{abstract}

{\small\tableofcontents\par}
\clearpage

\section{Introduction}\label{sec:intro}
Even a strict Nash equilibrium can be sensitive to a small probability that some player faces different payoffs. Strict robustness asks whether every sufficiently small incomplete-information perturbation still admits an equilibrium that plays the prescribed profile with high probability. In a supermodular game, a strict monotone potential gives a sufficient condition. With binary actions the condition is also necessary, as Morris, Oyama and Takahashi prove in~\cite[Theorems~1 and~2]{MOT23}. Oyama and Takahashi~\cite[pp.~12--13]{OT26} ask whether this equivalence and a related characterization of approximate robustness extend to games with more actions.

The first obstruction appears at four actions. In Section~\ref{sec:star} we give a~$4\times2\times2$ game in which every $(\eps,10^{-3})$-elaboration admits an equilibrium that plays the origin with probability at least~$1-258\eps$. To prove the bound, we assign two different costs to the same intermediate action according to how it is reached. Five beliefs of the first player, together with indifference conditions for the binary players, rule out any strict monotone potential on the original action space.

This distinction between an action and the sequence leading to it also explains our general criterion. A type that moves several times in a best-response iteration determines its whole list of moves. All incentive comparisons for that type must therefore be compatible with the same conditional distribution over paths. Section~\ref{sec:criterion} gives two finite tests based on this observation. In one direction, separating the path inequalities gives upper and lower bounds on equilibrium play. In the other, we turn a feasible path law into private signals by randomizing the dates of the moves so that a player's dates reveal little beyond the list itself.

Morris, Oyama and Takahashi~\cite[Theorem~2]{MOT26} establish the equivalence of strict and weak strict robustness when elaborations are restricted to be supermodular. We use their result to enforce the starting profile when it is not the bottom of the relevant order. For pure targets the path criterion extends the equivalence to arbitrary elaborations and gives a uniform linear bound on the equilibrium error.

Section~\ref{sec:positive} constructs potentials for strictly robust profiles when each player has at most three actions on each side of the target, including the target, or when one of two players is binary. Section~\ref{sec:two} gives an open set of~$3\times4$ games in which the origin is strictly robust. No game in this set can be approximated by games having the origin as a strict monotone potential maximizer. This answers the second question in~\cite{OT26}. The example also separates two ways of conditioning incentives in information design. Section~\ref{sec:sizes} completes the classification by action-set sizes.

\subsection{Actions and potentials}
Let~$I$ be a nonempty finite set of players. Player~$i$ has a finite chain of actions~$A_i=\{0,\ldots,m_i\}$ and a payoff function~$g_i\colon A\to\R$, where~$A=\prod_i A_i$. We fix these orders throughout. We call~$g$ \emph{supermodular} if, for every~$i$ and every~$k>h$ in~$A_i$, the payoff difference
\begin{equation*}
 D_i(k,h;z)=g_i(k,z)-g_i(h,z)
\end{equation*}
is weakly increasing in the opponents' profile~$z\in A_{-i}$ under the product order. Write~$\Delta(S)$ for the probability distributions on~$S$. For a belief~$p\in\Delta(A_{-i})$, a function~$f\colon A\to\R$ and a nonempty set~$J\subseteq A_i$, let
\begin{equation*}
 \br_i^f(p;J)=\operatorname*{arg\,max}_{a_i\in J}\E_p f(a_i,z)\,.
\end{equation*}
Beliefs may correlate the opponents' actions. Under increasing differences, raising the opponents' actions pointwise weakly raises both the greatest and the least best response on a fixed interval. Indeed, a higher action that weakly beats a lower one continues to do so, and a strict comparison remains strict.

Fix a target~$x\in A$ and write~$J_i^+=[x_i,m_i]$ and~$J_i^-=[0,x_i]$ for the two intervals of actions. Following~\cite[Definition~4]{MOT23}, we call~$x$ a \emph{strict monotone potential maximizer} (SMP maximizer) if some function~$v\colon A\to\R$ has its unique maximum at~$x$ and satisfies
\begin{equation}\label{eq:smp}
\begin{aligned}
 \max\br_i^v(p;J_i^+)&\ge \max\br_i^{g_i}(p;J_i^+)\,,\\
 \min\br_i^v(p;J_i^-)&\le \min\br_i^{g_i}(p;J_i^-)
\end{aligned}
\end{equation}
for every~$i$ and~$p$. The function~$v$ need not be supermodular. At the bottom profile~$\bzero$, only the first inequality matters. In particular, if the highest action ties for the best payoff, it must also maximize the expected potential.

\subsection{Elaborations}
An \emph{elaboration} has the same players and actions as~$g$, countable type sets~$T_i$, a common prior~$P$ on~$T=\prod_i T_i$ and bounded payoffs~$u_i\colon A\times T\to\R$. We discard types of zero marginal probability. Each player observes only their own type. Strategies assign mixed actions to types, with independent randomization conditional on the type profile. In a Bayes--Nash equilibrium (BNE), each type plays only actions that maximize its conditional expected payoff. We call~$\Pr(a\ne x)$ the \emph{error} at~$x$, with probability taken over both types and play.

A type~$t_i$ is \emph{good} at tolerance~$\eta$ if
\begin{equation}\label{eq:good}
 \E\!\left[\max_{a\in A}|u_i(a,t)-g_i(a)|\mid t_i\right]\le\eta\,.
\end{equation}
An $(\eps,\eta)$-elaboration has probability at least~$1-\eps$ of all types being good simultaneously. A type is \emph{strongly good} if, conditional on that type, the maximum in~\eqref{eq:good} is at most~$\eta$ almost surely. In a \emph{strong} $(\eps,\eta)$-elaboration all realized types are strongly good simultaneously with probability at least~$1-\eps$. An elaboration is \emph{supermodular} if~$u(\cdot,t)$ is supermodular for every~$t$. A separate payoff state can be integrated out conditional on~$t$. This preserves all interim incentives and can only reduce the left side of~\eqref{eq:good}. Conversely, one can include the entire type profile in the state.

The profile~$x$ is \emph{strictly robust} if for every~$\delta>0$ there exist~$\eps,\eta>0$ such that every $(\eps,\eta)$-elaboration admits a BNE with error at most~$\delta$. Quantifying only over strong elaborations gives \emph{weak strict robustness}. Either notion can also be restricted to supermodular elaborations~\cite{MOT26}. For any action distribution~$\nu$, its sup-norm distance from the point mass at~$x$ equals~$1-\nu(x)$. Setting~$\eta=0$ in the definition of strict robustness gives the robustness notion of Kajii and Morris~\cite{KM}.

\paragraph{Equilibrium in a box.}
Assign each type a nonempty interval of actions. Suppose all unrestricted best responses lie in the assigned intervals whenever opponents mix within theirs. Then these intervals support a BNE. Indeed, the product of the corresponding simplices is compact and convex in a locally convex space. Conditional payoffs are continuous in the product topology by boundedness and dominated convergence. Thus the mixed best-response correspondence on this product has closed graph and nonempty compact convex values. The Fan--Glicksberg fixed point theorem~\cite{Glicksberg} applies.

\section{A three-player counterexample}\label{sec:star}
The first player chooses~$k\in\{0,1,2,3\}$ and the other two choose~$b,c\in\{0,1\}$. Their payoffs are~$G_k(b,c)$, $bB_k$ and~$cC_k$, respectively, where
\begin{equation}\label{eq:game}
\begin{array}{c|rrrr|rr}
 &\multicolumn{4}{c|}{G_k(b,c)}&&\\
 k&00&01&10&11&B_k&C_k\\ \hline
 0&0&0&0&0&-1&-5\\
 1&-3&-1&0&1&0&0\\
 2&-5&-1&-1&3&0&3\\
 3&-8&-2&-2&4&2&10
\end{array}
\end{equation}
The successive row differences are~$(-3,-1,0,1)$, $(-2,0,-1,2)$ and~$(-3,-1,-1,1)$. Each is increasing in the product order, and both~$B$ and~$C$ are increasing. Thus the game is supermodular. The origin is a strict Nash equilibrium.

\begin{theorem}\label{thm:star}
Every $(\eps,10^{-3})$-elaboration of~\eqref{eq:game} admits a BNE with~$\Pr(a\ne\bzero)\le258\eps$. The origin is not an SMP maximizer.
\end{theorem}

\subsection{Two labels for one action}
We construct a box of equilibrium actions by minimizing an auxiliary cost. The cost distinguishes two ways to reach action~$2$, directly from~$0$ or via~$1$. Both give the same upper bound on play.

Give the first player five labels~$0,1,2a,2b,3$ of respective ranks~$0,1,2,2,3$. Write~$r(l)$ for the rank of label~$l$. The binary players use their actions as labels. Define the costs
\begin{equation}\label{eq:cost}
\begin{array}{c|rrrr}
 W&00&01&10&11\\ \hline
 0 &0&30&34&64\\
 1 &54&48&34&34\\
 2a&60&42&46&28\\
 2b&66&48&40&22\\
 3 &129&69&61&1
\end{array}
\end{equation}
For the first player, componentwise subtraction gives
\begin{align}
 W_0-W_1&\ge18G_1\,,\qquad W_0-W_{2a}=12G_2\,,\qquad W_1-W_{2b}=6(G_2-G_1)\,,\label{eq:c1}\\
 W_l-W_3&\ge d_l(G_3-G_2)\,,\qquad (d_0,d_1,d_{2a},d_{2b})=(43,27,27,21)\,.\label{eq:c2}
\end{align}
For the binary players, with~$k=r(l)$, the comparisons are
\begin{equation}\label{eq:bin}
 W_l(0,c)-W_l(1,c)\ge34B_k\,,\qquad W_l(b,0)-W_l(b,1)\ge6C_k\,.
\end{equation}

Classify types at tolerance~$\eta=10^{-3}$ and assign each bad type its highest label. Over all deterministic assignments of labels to good types, minimize the ex ante expectation of
\begin{equation*}
 \widetilde W(l,b,c)=W_l(b,c)-\frac{r(l)+b+c}{10}\,.
\end{equation*}
A minimum exists by compactness of the product of finite label sets and continuity of the expectation by dominated convergence. Let~$U_i(t_i)$ be the assigned rank at a minimum. The tilted cost vanishes at the origin and lies in~$[1/2,129]$ elsewhere. By comparison with the assignment giving all good types label~$0$,
\begin{equation}\label{eq:bound}
 \tfrac12 P(U\ne\bzero)\le\E\widetilde W\le129\eps\,.
\end{equation}

Suppose that all types mix within~$[0,U_i(t_i)]$. If a good first-player type with label~$l$ has a best response~$k>r(l)$, then~\eqref{eq:c1}--\eqref{eq:c2} supply a label~$l'$ of rank~$k$, an action~$h<k$ and a coefficient~$0<d\le43$ with
\begin{equation*}
 W_l-W_{l'}\ge d(G_k-G_h)\,.
\end{equation*}
In particular, for~$k=2$ we use~$2a$ from~$0$ and~$2b$ from~$1$. For~$k=3$ the benchmark~$h$ is always~$2$, even if the assigned rank is lower.

Conditional on this type, optimality and~\eqref{eq:good} give~$\E[G_k-G_h\mid t_i]\ge-2\eta$ against actual play. Raising the opponents' actions to their assigned ranks preserves the bound by increasing differences. Changing just this type's label to~$l'$ therefore reduces the conditional expected cost by at least
\begin{equation*}
 \frac{k-r(l)}{10}-2d\eta\ge\frac{1}{10}-\frac{86}{1000}>0\,.
\end{equation*}
Since the type has positive probability, this contradicts minimality. For a binary player assigned~$0$, the same argument uses~\eqref{eq:bin} with~$d=34$ or~$6$. Bad types have their full action sets. The box argument of Section~\ref{sec:intro} now gives a BNE whose error is bounded by~$P(U\ne\bzero)\le258\eps$.

\subsection{Five beliefs of the first player}
Suppose that~$v$ is a strict monotone potential for the origin. Write~$F=v(\bzero)-v$, so that~$F_0(00)=0$ and all other entries are positive. Maximizing expected potential amounts to minimizing expected~$F$. Within this proof let
\begin{equation*}
 x=\max_c\{F_0(1,c)-F_0(0,c)\}\,,\qquad
 y=\max_b\{F_0(b,1)-F_0(b,0)\}\,.
\end{equation*}
Taking~$c=0$ and~$b=0$, respectively, shows that~$x,y>0$. Also~$F_0\le(0,y,x,x+y)$ componentwise.

Indifference of the binary players imposes, for~$k\ge1$,
\begin{equation}\label{eq:binarybound}
 F_k(0,c)-F_k(1,c)\ge xB_k\,,\qquad
 F_k(b,0)-F_k(b,1)\ge yC_k/5\,.
\end{equation}
Indeed, choose~$c_x$ attaining the maximum defining~$x$. Give the player choosing~$b$ a belief on~$(0,c_x)$ and~$(k,c)$ with weights~$B_k$ and~$1$. The expected gain from~$1$ is zero because~$B_0=-1$. By~\eqref{eq:smp}, action~$1$ must minimize expected cost, which gives the first inequality even when~$B_k=0$. For the second, use a maximizer~$b_y$ for~$y$ and weights~$C_k$ and~$5$ on~$(0,b_y)$ and~$(k,b)$.

The following table gives five unnormalized beliefs for the first player and their dot products with the payoff rows.
\begin{equation*}
\begin{array}{c|rrrr|rrrr}
 &00&01&10&11&G_0&G_1&G_2&G_3\\ \hline
 L&0&0&1&0&0&0&-1&-2\\
 X&0&1&0&1&0&0&2&2\\
 Y&0&0&1&1&0&1&2&2\\
 P&0&3&0&1&0&-2&0&-2\\
 Q&0&0&2&1&0&1&1&0
\end{array}
\end{equation*}
At~$L$ some minimizing row~$j\ge1$ satisfies~$F_j(10)\le x$. By~\eqref{eq:binarybound}, $F_j(11)\le x$ as well. Row~$3$ must minimize cost at both~$X$ and~$Y$. Since~$F_3(11)>0$, the binary comparisons give~$F_3(01)>2x$ and~$F_3(10)>2y$. Comparing rows~$3$ and~$j$ at~$Y$ yields~$2y<F_3(10)+F_3(11)\le2x$.

Put~$r=F_2(01)$, $w=F_2(10)$ and~$t=F_2(11)$. Comparing row~$3$ with row~$2$ at~$X$ and~$Y$, then applying~\eqref{eq:binarybound} to row~$2$, gives
\begin{equation}\label{eq:f1}
 r+t>2x\,,\qquad w+t>2y\,,\qquad w-t\ge3y/5\,,\qquad r\ge t\,.
\end{equation}
At~$P$ a minimizing row has index at least~$2$. Row~$3$ costs more than~$6x>x+4y$, whereas row~$0$ costs at most~$x+4y$. Thus row~$2$ minimizes cost and~$3r+t\le x+4y$. Since~$3r+t\ge2(r+t)>4x$, we obtain~$3x<4y$. At~$Q$ a minimizing row again has index at least~$2$. Row~$3$ costs more than~$4y>3x$ and row~$j$ costs at most~$3x$. We have proved
\begin{equation}\label{eq:f2}
 3r+t\le x+4y\,,\qquad 2w+t\le3x\,.
\end{equation}
The first three comparisons in~\eqref{eq:f1} and both in~\eqref{eq:f2} give the contradiction
\begin{align*}
 0 &\le 18(r+t-2x)+9(w+t-2y)+11(w-t-3y/5)\\
   &\qquad +6(x+4y-3r-t)+10(3x-2w-t)=-3y/5<0\,.
\end{align*}
This proves Theorem~\ref{thm:star}. \hfill$\square$

The two labels of rank~$2$ in~\eqref{eq:cost} allow the comparisons from~$0$ and~$1$ to use different cost rows. A potential on the original action space must use one row for action~$2$ at every belief. Changing the orders cannot restore such a potential while preserving supermodularity. Strict monotonicity of~$C$ fixes the order of~$k$ once the order of~$c$ is chosen, and the nonconstant function~$B$ then fixes the order of~$b$. Simultaneous reversal only interchanges the two inequalities in~\eqref{eq:smp}.

\section{A finite path criterion}\label{sec:criterion}
When a player moves more than once in a best-response process, the player's type determines all of those moves. Conditioning on that type therefore reveals the entire list of actions the player visits. We use this observation to formulate two finite systems of linear inequalities, one for upward moves from~$x$ and one for downward moves.

An \emph{upward path} starts at~$x$ and strictly raises one coordinate at each step. It may skip levels and stop at any time. Write~$\calP$ for the set of nonempty upward paths in~$J^+=\prod_i J_i^+$. For~$p\in\calP$, let~$L_i(p)$ list the successive new actions of player~$i$, omitting~$x_i$. Write~$z_{ij}(p)$ for the opponents' profile just before the $j$th move of~$i$.

A law~$\rho\in\Delta(\calP)$ is \emph{feasible} if, for every~$i$, every nonempty list~$L=(k_1,\ldots,k_s)$ of that player, every~$1\le j\le s$ and every~$x_i\le h<k_j$,
\begin{equation}\label{eq:path}
 \sum_{p:L_i(p)=L}\rho(p)D_i(k_j,h;z_{ij}(p))\ge0\,.
\end{equation}
Thus all moves on a list of positive probability use the same conditional law of paths. The opponents' profile in the comparison may change from one move to the next. The benchmark~$h$ can lie below the action from which the player moves. A list of probability zero imposes no restriction. If~$\calP$ is empty, no probability law exists and the system is infeasible. With binary actions and~$x=\bzero$, each nonempty list consists of action~$1$ alone, and~\eqref{eq:path} gives the single-state sequential obedience inequalities of~\cite{MOT24} on nonempty sequences.

For the \emph{downward} system apply the same construction after replacing every coordinate~$a_i$ by~$m_i-a_i$ and relabeling the payoffs accordingly. Reversing all orders preserves increasing differences.

\begin{theorem}[Path criterion]\label{thm:path}
Let~$g$ be a finite supermodular game and let~$x$ be a pure profile. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
 \item\label{it:all} The profile~$x$ is strictly robust to all elaborations.
 \item\label{it:weak} The profile~$x$ is weakly strictly robust to supermodular elaborations.
 \item\label{it:none} Both the upward and downward systems~\eqref{eq:path} are infeasible.
\end{enumerate}
Under these conditions there exist~$C<\infty$ and~$\eta_0>0$, depending only on~$g,x$, such that every $(\eps,\eta_0)$-elaboration admits a BNE with error at most~$C\eps$.
\end{theorem}

Both weak strict robustness to all elaborations and strict robustness to supermodular elaborations lie between~\ref{it:all} and~\ref{it:weak}. They are therefore equivalent to the three conditions as well. The implication from~\ref{it:all} to~\ref{it:weak} follows from inclusion of the classes of elaborations. We prove the other two implications separately. Throughout the proof let
\begin{equation*}
 M=\max\{1,\max_i\|g_i\|_\infty\}\,,\qquad H=\max\{1,\max_i m_i\}\,.
\end{equation*}

\subsection{From infeasibility to equilibrium bounds}\label{sec:bounds}
Assume~\ref{it:none}. For the upward system, infeasibility means that the convex hull of the columns in~\eqref{eq:path} is disjoint from the nonnegative orthant. The hull is compact. Strict separation from the orthant gives a nonnegative normal, which we rescale to obtain coefficients~$\lambda_{i,L,j,h}\ge0$ such that, for every~$p\in\calP$,
\begin{equation}\label{eq:dual}
 S(p)=\sum_i\sum_{j=1}^{|L_i(p)|}\ \sum_{x_i\le h<k_{ij}}
 \lambda_{i,L_i(p),j,h}\,D_i(k_{ij},h;z_{ij}(p))\le-1\,,
\end{equation}
where~$k_{ij}$ is entry~$j$ of~$L_i(p)$. Conversely, averaging~\eqref{eq:dual} under a feasible law would give a nonnegative left side. Use zero weights if there are no nonempty paths, and set~$S(\varnothing)=0$.

Write~$\Lambda^+$ and~$\Lambda^-$ for the sums of all coefficients from the two systems. Choose~$\zeta>0$ so that~$\zeta H\max\{\Lambda^+,\Lambda^-\}\le1/2$, and fix~$0<\eta_0<\zeta/2$. Consider an arbitrary $(\eps,\eta_0)$-elaboration.

\paragraph{Upper bounds.}
Start at~$U_i^0(t_i)=x_i$. In each round~$n+1$ set every bad type to~$m_i$. Each good type chooses the greatest maximizer over~$k\in J_i^+$ of
\begin{equation*}
 \E[g_i(k,U^n_{-i}(t_{-i}))\mid t_i]+\zeta k\,.
\end{equation*}
The first update weakly raises every coordinate. Increasing differences then imply by induction that the sequence is nondecreasing. Each type's action stabilizes on its finite chain, possibly at a different round for each type. Write~$U$ for the limit. For each good type, passing to the limit in the payoff comparisons by dominated convergence shows that~$U_i(t_i)$ maximizes the tilted payoff against~$U_{-i}$.

At each type profile, record all strict moves in order of rounds, using a fixed order of players within each round. The resulting path is empty exactly when~$U=x$. A player's list and the rounds of its moves depend only on its type, even though the positions of those moves in the path may depend on all types. Immediately before a recorded move, opponents are weakly above their levels at the end of the preceding round. Thus for every good type making move~$j$ on list~$L$,
\begin{equation*}
 \E[D_i(k_j,h;z_{ij}(p))\mid t_i]\ge-\zeta(k_j-h)\ge-\zeta H
 \qquad(x_i\le h<k_j)\,.
\end{equation*}
For a bad type the difference is at least~$-2M$.

Set~$q=P(U\ne x)$. For any fixed nonempty list, its probability is at most~$q$ and the probability of that list occurring at a bad type is at most~$\eps$. Multiply each conditional bound by the corresponding nonnegative coefficient and integrate over types. By~\eqref{eq:dual},
\begin{equation*}
 -q\ge\E S(p)\ge-\Lambda^+(\zeta Hq+2M\eps)\,,
 \qquad q\le4M\Lambda^+\eps\,.
\end{equation*}

\paragraph{Lower bounds and actual play.}
In reversed coordinates the tilt is~$\zeta(m_i-a_i)$. The same construction gives lower bounds~$L_i^-(t_i)$ with~$P(L^-\ne x)\le4M\Lambda^-\eps$. Type by type we have~$L^-\le x\le U$. Bad types have the full interval.

Suppose all types mix inside these bounds. For a good type and an action~$k>U_i(t_i)$, increasing differences and optimality at the upper limit give
\begin{equation*}
 \E[D_i(k,U_i;a_{-i})\mid t_i]\le
 \E[D_i(k,U_i;U_{-i})\mid t_i]\le-\zeta(k-U_i)\,.
\end{equation*}
The true gain is at most~$-\zeta+2\eta_0<0$ by~\eqref{eq:good}. Reversing the orders excludes actions below~$L_i^-$. The box argument gives a BNE. Its error is at most~$P(U\ne x)+P(L^-\ne x)$, proving~\ref{it:all} with~$C=4M(\Lambda^++\Lambda^-)$.

\subsection{Concealing the positions of moves}
To prove necessity, we will attach a date to each move on a player's list. The dates must reveal little about the positions of these moves in the path. A common random shift of a fixed schedule would reveal the exact gaps between successive moves of the same player. We use the following finite form of Jakobsen's result~\cite{Jakobsen} and give a proof.

\begin{lemma}\label{lem:times}
For every integer~$d\ge1$ and every~$\xi>0$ there exist~$N<\infty$ and random integers~$1\le T_1<\cdots<T_d\le N$ such that
\begin{equation*}
 \TV\bigl(\mathcal L(T_J),\mathcal L(T_K)\bigr)\le\xi
 \qquad(J,K\subseteq\{1,\ldots,d\},\ |J|=|K|)\,.
\end{equation*}
Here~$T_J$ lists the selected coordinates in increasing order and~$\TV$ is half the~$\ell^1$ distance.
\end{lemma}
\begin{proof}
Index the pairs of distinct equal-sized subsets by~$a=(J,K)$ and let~$b$ be their number. If~$b=0$, take~$T_1=1$. Otherwise, for each pair let~$f_a$ range over all functions from increasing tuples of the corresponding length in~$\{1,\ldots,N\}$ to~$[0,1]$. For any law of~$T$, the maximum of
\begin{equation*}
 \E\sum_{a=(J,K)}\bigl(f_a(T_J)-f_a(T_K)\bigr)
\end{equation*}
over the tests is the sum of the total variation distances. The law and the tests range over finite-dimensional compact convex polytopes, and the expression is bilinear.

Fix the tests. For each tuple length, color each subset of that size by the vector of the corresponding test values rounded down to a mesh smaller than~$\xi/b$. The number of colors is bounded independently of the tests and of~$N$. Repeated application of the finite Ramsey theorem gives, for a sufficiently large common~$N$, a set of size~$d$ homogeneous for every length. Its increasing tuple gives a sum at most~$\xi$. By the minimax theorem a single law then makes the maximum at most~$\xi$, as required.
\end{proof}

\subsection{From a feasible law to an elaboration}\label{sec:necessity}
Assume~\ref{it:weak} and suppose the upward system admits a feasible law~$\rho$. For arbitrary~$\eps,\eta>0$ we construct a strong supermodular $(\eps,\eta)$-elaboration in which every BNE has error one. A feasible downward law yields the same contradiction after reversal. Choose~$0<\zeta<\eta/H$ and~$\tau>0$ with~$4M\tau<\zeta$.

\paragraph{Signals and posteriors.}
Draw~$p$ from~$\rho$. Independently draw the dates of Lemma~\ref{lem:times} with~$d=\sum_i(m_i-x_i)$, choosing~$\xi>0$ so that~$2|I|\xi/\tau<\eps/3$. Feasibility implies~$d\ge1$. Assign the first~$|p|$ dates to the successive moves. Player~$i$ receives a signal~$s_i$ consisting of~$L_i(p)$ and the dates of its own moves. Use the induced joint distribution of signals as the prior and discard signals of zero probability.

For the following comparison use the full finite signal space, including signals of zero probability. For a fixed player let~$\mu$ be the joint law of~$(p,s_i)$. Define~$\nu$ by keeping the path and list but reporting the first~$|L_i(p)|$ dates irrespective of the positions of the player's moves. Conditional on each path, the two signal laws differ in total variation by at most~$\xi$, so~$\TV(\mu,\nu)\le\xi$. Under~$\nu$ the reported dates are independent of the path given the list. For lists of positive probability put~$K(s_i,\cdot)=\rho(\cdot\mid L_i)$ regardless of the dates, and choose~$K$ arbitrarily on null lists. Thus~$\nu=\nu_s K$, where~$\mu_s,\nu_s$ are the signal marginals and~$\nu_s K$ denotes the joint law obtained using this kernel. It follows that
\begin{equation}\label{eq:tv}
\begin{aligned}
 \E_{\mu_s}\TV\bigl(\mu(\cdot\mid s_i),K(s_i,\cdot)\bigr)
 &=\TV(\mu,\mu_s K)\\
 &\le\TV(\mu,\nu)+\TV(\nu_s,\mu_s)\le2\xi\,.
\end{aligned}
\end{equation}
Call a signal exceptional if the distance inside the expectation exceeds~$\tau$. Markov's inequality and a union bound give probability less than~$\eps/3$ that any player receives an exceptional signal.

\paragraph{A lower bound at the starting profile.}
At~$x=\bzero$ every player already plays weakly above the target action. For a general target we need an auxiliary game to enforce this bound. By~\cite[Theorem~2 and Definition~6]{MOT26}, condition~\ref{it:weak} implies that the point mass at~$x$ is strongly limit fully implementable by supermodular elaborations. Explicitly, for~$0<2\alpha<\zeta$ there is a strong supermodular $(\eps/4,\alpha)$-elaboration with a unique equilibrium action distribution assigning probability at least~$1-\eps/4$ to~$x$. Write~$v,Q,u^0$ for its type profile, prior and payoffs.

Iterate the least best response in this auxiliary game from the bottom, writing~$b^n$ for the successive pure profiles of actions as functions of types. By increasing differences the iterates increase. The pointwise limit~$\ell$ is a pure BNE by dominated convergence, since each type's action eventually stabilizes. Uniqueness of the action distribution and the strong elaboration bound give
\begin{equation*}
 Q(\ell(v)\ne x)\le\eps/4\,,\qquad
 Q(\text{some type fails the strong bound at }\alpha)\le\eps/4\,.
\end{equation*}
At the bottom target omit the auxiliary draw and take~$\ell=\bzero$, with no failures of the strong bound.

\paragraph{Combining the experiments.}
Draw the signals and the auxiliary types independently. Player~$i$ observes~$(s_i,v_i)$. Force this type to play~$m_i$ by giving it payoff~$a_i$ if its signal is exceptional, if~$v_i$ fails the strong bound, or if~$\ell_i(v_i)\ne x_i$. Give every other type payoff~$g_i(a)+\zeta a_i$. Each event defining a forced type is observable by that type. The probability of any forced type is less than~$\eps/3+2\eps/4<\eps$. At every unforced type the payoff differs from~$g_i$ by at most~$\zeta H<\eta$ for every realization. Both payoff specifications preserve increasing differences, so this is a strong supermodular $(\eps,\eta)$-elaboration.

Fix any BNE of the product game. At~$x=\bzero$ the starting bound is automatic. Otherwise, we first show that every action in the support of type~$(s_i,v_i)$ is at least~$b_i^n(v_i)$ for every~$n$. The claim holds at~$n=0$ and at every forced type. For the induction step take an unforced type and put~$k=b_i^{n+1}(v_i)$. For each~$h<k$ the auxiliary expected gain from~$k$ over~$h$ against~$b^n_{-i}$ is nonnegative. Independence leaves the conditional law of~$v_{-i}$ given~$v_i$ unchanged upon observing~$s_i$. Replacing~$u_i^0$ by~$g_i$ costs at most~$2\alpha$. By induction the actual opponents play weakly above~$b^n_{-i}$, so increasing differences preserve the lower bound. The tilt adds at least~$\zeta>2\alpha$, excluding~$h$. Passing to the limit gives the bound~$\ell_i(v_i)$. All types therefore play at least~$x_i$, since types with~$\ell_i(v_i)\ne x_i$ are forced to play~$m_i$.

\paragraph{Induction over dates.}
We prove in order of the dates~$1,\ldots,N$ that each type plays at least every level on its list scheduled by that date. Consider an unforced type with move~$k_j$ at the current date. For every realization consistent with this type, the preceding bounds on play and the induction hypothesis put opponents weakly above~$z_{ij}(p)$. Conditional on~$(s_i,v_i)$ the path law is~$\mu(\cdot\mid s_i)$ by independence. Its distance from~$\rho(\cdot\mid L_i)$ is at most~$\tau$. Since~$|D_i|\le2M$, feasibility and increasing differences give, for~$x_i\le h<k_j$,
\begin{equation*}
 \E[D_i(k_j,h;a_{-i})\mid s_i,v_i]
 \ge \E_{\rho(\cdot\mid L_i)}D_i(k_j,h;z_{ij}(p))-4M\tau\ge-4M\tau\,.
\end{equation*}
The tilt makes the gain strictly positive. Actions below~$x_i$ have already been excluded, and forced types play the top action. This completes the induction for every action in the support of every type. The dates enter only the signals. All actions in the elaboration are chosen simultaneously.

Every sampled path contains at least one strict move. Hence~$\Pr(a=x)=0$ in every BNE, contradicting~\ref{it:weak} for any~$\delta<1$. This proves Theorem~\ref{thm:path}. \hfill$\square$

\section{When strict robustness yields a potential}\label{sec:positive}
To construct a potential, we would like to attach a weight to a move using only its endpoints and the current opponents' actions. The coefficients in~\eqref{eq:dual}, however, may depend on the entire list. We first show when the list can be recovered from a single transition. We then give a different construction for two players when one is binary.

\subsection{At most three levels on each side}
\begin{theorem}\label{thm:three}
Let~$g$ be a finite supermodular game. If~$|J_i^+|\le3$ and~$|J_i^-|\le3$ for every player~$i$, then~$x$ is strictly robust if and only if it is an SMP maximizer.
\end{theorem}

This covers every target when each player has at most three actions. It also covers interior targets in larger games, for example the middle profile when every player has five actions.

\begin{proof}
Sufficiency follows from~\cite[Theorem~1]{MOT23}. Suppose~$x$ is strictly robust. By Theorem~\ref{thm:path} there is no feasible upward law. Pool paths by each transition~$i\colon a\to k$, retaining the comparisons with all~$x_i\le h<k$. The resulting inequalities are
\begin{equation}\label{eq:edge}
 \sum_{p\text{ containing }i:a\to k}
 \rho(p)D_i(k,h;z_{i,a\to k}(p))\ge0\,,
\end{equation}
where~$z_{i,a\to k}$ is the opponents' profile just before that transition. Each inequality is a sum of inequalities in~\eqref{eq:path}. We show that feasibility of the pooled system would imply feasibility of the original system, possibly for a different law.

\emph{Fixing the endpoint.}
Suppose~$\rho$ satisfies~\eqref{eq:edge}. Take~$n$ independent paths with law~$\rho$ and read their moves in succession, starting at~$x$. At a proposed move to~$k$, replace the current action by its maximum with~$k$ and omit the move if nothing changes. The first block alone produces a nonempty path.

The resulting law still satisfies~\eqref{eq:edge}. Indeed, condition on the running profile~$y$ just before a fresh block. A proposed transition~$a\to k$ of player~$i$ survives precisely when~$y_i<k$, in which case the recorded transition is~$(y_i\vee a)\to k$. The opponents at that move dominate those on the fresh path. For a fixed recorded transition~$c\to k$ and comparison~$h$, the conditional expected contribution of this block is therefore at least
\begin{equation*}
 \ind_{\{y_i<k\}}\!
 \sum_{\substack{x_i\le a<k\\y_i\vee a=c}}
 \ \sum_{p\text{ containing }i:a\to k}
 \rho(p)D_i(k,h;z_{i,a\to k}(p))\ge0\,.
\end{equation*}
Here independence gives the original law for the fresh path. Averaging over~$y$ and summing over blocks proves the claim.

Let~$M_i$ be the largest terminal action that player~$i$ reaches with positive probability under~$\rho$, and let~$q_i$ be the probability of attaining it. The terminal profile of the concatenation is the coordinatewise maximum of the sampled endpoints. Its probability of differing from~$(M_i)_i$ is at most~$\sum_i(1-q_i)^n$. Take a subsequential limit of the laws on the finite path space. The limit satisfies~\eqref{eq:edge} and has this fixed endpoint almost surely.

With at most three levels and a fixed endpoint, any transition of a given player determines both the player's full list and the index of the move. Indeed, when two levels lie above the start, the paths to the highest level either jump directly or pass through the middle level. The two lists have no transition in common. Thus on the support of the limiting law each full-list comparison coincides with a pooled comparison. This contradicts infeasibility of~\eqref{eq:path}.

\emph{From transitions to a potential.}
Separating the infeasible pooled system as in Section~\ref{sec:bounds} gives nonnegative coefficients~$\beta_{i,a,k,h}$ such that every nonempty path has weight at most~$-1$ when a move~$i\colon a\to k$ against~$z$ receives weight
\begin{equation*}
 e_{i,a,k}(z)=\sum_{x_i\le h<k}\beta_{i,a,k,h}D_i(k,h;z)\,.
\end{equation*}
Set~$v^+(x)=0$. For each other point of~$J^+$ let~$v^+$ be the maximum weight of a path from~$x$ to that point. Every such point is reachable and has negative value. Appending one move to a maximizing path, possibly the empty path, gives
\begin{equation*}
 v^+(k,z)-v^+(a,z)\ge e_{i,a,k}(z)\,.
\end{equation*}
Fix a belief on~$J^+_{-i}$ and let~$k$ be the greatest nominal best response on~$J_i^+$. For every~$a<k$ in that interval, the expected right side is nonnegative. Hence~$k$ weakly beats every lower action under~$v^+$, so the greatest maximizer of expected~$v^+$ is at least~$k$.

\emph{Combining the two sides.}
Apply the construction in reversed order to obtain~$v^-$ on~$J^-=\prod_i J_i^-$, again with unique maximum zero at~$x$. For all~$a\in A$ put
\begin{equation}\label{eq:glue}
 v(a)=v^+(a\vee x)+v^-(a\wedge x)\,.
\end{equation}
At~$a\ne x$ at least one term is negative and neither is positive. For any belief on~$A_{-i}$ and own action in~$J_i^+$, the second term is independent of the own action. Replacing~$z$ by~$z\vee x_{-i}$ weakly raises the greatest nominal best response by increasing differences. The comparison for~$v^+$ at the resulting belief therefore gives the upper inequality of~\eqref{eq:smp} at the original belief. Replacing~$z$ by~$z\wedge x_{-i}$ weakly lowers the least nominal best response on~$J_i^-$, yielding the lower inequality.
\end{proof}

\subsection{One binary player in a two-player game}
\begin{proposition}\label{prop:binary}
In a finite two-player supermodular game with one binary player, a pure profile is strictly robust if and only if it is an SMP maximizer.
\end{proposition}
\begin{proof}
Again, sufficiency follows from~\cite[Theorem~1]{MOT23}. For necessity suppose the profile is strictly robust. Work on each side separately and combine the potentials by~\eqref{eq:glue}. If neither coordinate varies on a side, use the zero function there. If only one varies, its starting action must be uniquely optimal. Otherwise a jump to the greatest best response would give a feasible path law. The active player's payoff, shifted to vanish at the start, then supplies the required potential.

Relabel a side on which both coordinates vary as~$\{0,\ldots,m\}\times\{0,1\}$ with target~$(0,0)$. Write~$k(p)$ for the first player's greatest best response when the binary player chooses~$1$ with probability~$p$. Write~$b(j)$ for the binary player's gain from~$1$ against~$j$. Both functions are nondecreasing. Finiteness and the closed graph of best responses imply that~$k$ is a right-continuous step function. Infeasibility of the path test gives~$k(0)=0$, since otherwise the first player alone could move to~$k(0)$.

We claim that
\begin{equation}\label{eq:integral}
 \int_0^1 b(k(p))\,dp<0\,.
\end{equation}
Take the successive jumps of~$k$, including a possible jump at~$1$. Draw~$U$ uniformly on~$[0,1]$ and insert the binary move just after all jumps with thresholds at most~$U$. This produces a law on finitely many nonempty paths with the same lists on every path. At a jump with threshold~$t$, the binary action has already risen to~$1$ with probability~$\Pr(U<t)=t$. The new level~$k(t)$ is optimal at this belief. At the binary move the opponent's level is~$k(U)$. If the integral were nonnegative, all full-list comparisons would hold, contrary to Theorem~\ref{thm:path}.

Choose~$\theta>0$ small enough that~$d(j)=b(j)+\theta(j+1)$ still satisfies~\eqref{eq:integral} in place of~$b$. Thus~$d$ is strictly increasing. Put~$r_j=\inf\{p:k(p)\ge j\}$ for~$1\le j\le m$, with~$r_j=2$ for an empty set. These thresholds are positive and nondecreasing, and~$k(p)\ge j$ exactly when~$p\ge r_j$. Define
\begin{equation*}
 v(j,0)=-\sum_{l=1}^j r_l\bigl(d(l)-d(l-1)\bigr)\,,\qquad
 v(j,1)=v(j,0)+d(j)\,.
\end{equation*}
The binary comparison holds because~$d\ge b$ pointwise. For the first player the expected increment from~$j-1$ to~$j$ is~$(p-r_j)(d(j)-d(j-1))$. The greatest maximizing index is therefore exactly~$k(p)$, including at a shared threshold.

Column~$0$ has unique maximum zero at~$j=0$. The maximum in column~$1$ is
\begin{equation*}
 d(0)+\sum_{j:r_j\le1}(1-r_j)\bigl(d(j)-d(j-1)\bigr)
 =\int_0^1 d(k(p))\,dp<0\,,
\end{equation*}
where the equality follows by integrating the indicators of~$\{p\ge r_j\}$. Thus the origin uniquely maximizes the potential on this side.
\end{proof}

\section{A two-player counterexample}\label{sec:two}
Consider the following game of size~$3\times4$. Each matrix has the corresponding player's own actions in its rows. Thus the payoffs at~$(i,j)$ are~$G_{ij}$ and~$H_{ji}$, with indices starting at zero.
\begin{equation}\label{eq:two}
 G=\begin{pmatrix}0&0&0&0\\-24&-20&-2&20\\-38&-27&-3&24\end{pmatrix},
 \qquad
 H=\begin{pmatrix}0&0&0\\-6&7&11\\-21&18&24\\-28&17&42\end{pmatrix}.
\end{equation}
Each adjacent own-action difference increases strictly with the opponent's action.

\begin{theorem}\label{thm:two}
The origin in~\eqref{eq:two} is strictly robust and is not an SMP maximizer. Both properties hold throughout a nonempty open set of~$3\times4$ games with strictly increasing differences.
\end{theorem}

\subsection{A bound for every interleaving}\label{sec:scores}
We give coefficients for~\eqref{eq:dual}. Abbreviate the list~$(1,2)$ by~$12$, and likewise for other lists. In each row of the table, $[kh]$ denotes the payoff difference between~$k$ and~$h$ evaluated against the opponent's action just before the move to~$k$. Omitted coefficients are zero.
\begin{equation*}
\begin{array}{c|l@{\qquad}c|l}
 \multicolumn{2}{c}{G}&\multicolumn{2}{c}{H}\\
 L&\text{Weighted differences}&L&\text{Weighted differences}\\ \hline
 1&24[10]&1&[10]\\
 2&29[20]+3[21]&2&[21]\\
 12&29[10]+32[21]&3&26[30]\\
 &&12&[10]\\
 &&13&56[10]+17[31]\\
 &&23&25[20]+5[30]+2[31]\\
 &&123&9[10]+23[20]+8[31]
\end{array}
\end{equation*}

For fixed lists~$a,b$ let~$F(s,t)$ be the maximum score over interleavings of their first~$s$ and~$t$ moves, using the weights for the \emph{complete} lists. Write~$A_s(j)$ and~$B_t(i)$ for the weighted differences at the respective moves against~$j$ and~$i$. Set~$a_0=b_0=0$ and~$F(0,0)=0$. Splitting by the last move gives
\begin{equation*}
 F(s,t)=\max\{F(s-1,t)+A_s(b_t),\ F(s,t-1)+B_t(a_s)\}\,,
\end{equation*}
omitting terms with negative indices.

For lists~$(2,13)$, placing the row player's move first, second or third gives scores~$-1,-613,-2$, respectively. The table gives~$F(|a|,|b|)$ for all pairs of lists.
\begin{equation}\label{eq:scores}
\begin{array}{c|rrrrrrrr}
 a\backslash b&\varnothing&1&2&3&12&13&23&123\\ \hline
 \varnothing&\text{--}&-6&-15&-728&-6&-710&-709&-713\\
 1&-576&-486&-63&-134&-54&-14&-21&-19\\
 2&-1144&-810&-105&-20&-96&-1&-1&-5\\
 12&-1144&-810&-105&-20&-96&-1&-1&-3
\end{array}
\end{equation}
Every nonempty path has score at most~$-1$. The downward path space at the origin is empty. Section~\ref{sec:bounds} therefore gives strict robustness.

\subsection{Three cancellation identities}
Suppose that~$V$ is a strict monotone potential for the origin. For nonnegative, possibly unnormalized beliefs let
\begin{equation*}
 R_{rs}(p)=\sum_j p_j(V_{rj}-V_{sj})\,,\qquad
 C_{rs}(q)=\sum_i q_i(V_{ir}-V_{is})\,.
\end{equation*}
The subscripts refer to actions in the original game, so~$C_{rs}$ compares columns of~$V$.

\paragraph{Normalizing column one.}
We may choose~$V$ so that~$C_{10}(q)\ge0$ whenever column~$1$ is a best response for~$H$. To see this, let~$K$ be the compact convex polytope of normalized beliefs at which~$1$ is optimal for~$H$. The set is nonempty, as the belief proportional to~$(11,15,0)$ shows. By~\eqref{eq:smp}, $\max_{j\ge1}C_{j0}(q)\ge0$ for each~$q\in K$. Minimax gives
\begin{equation*}
 \max_{\lambda\in\Delta(\{1,2,3\})}\min_{q\in K}
 \sum_{j=1}^3\lambda_j C_{j0}(q)=\min_{q\in K}\max_{j\ge1}C_{j0}(q)\ge0\,.
\end{equation*}
Replace column~$1$ of~$V$ by the convex combination of columns~$1,2,3$ given by a maximizing~$\lambda$. This preserves the unique maximum at~$(0,0)$. If the greatest nominal column response is at least~$2$, an original maximizing column at least that high remains unchanged, and the mixture cannot exceed it. If the greatest response is~$1$, the new comparison with~$0$ suffices.

For the row player, evaluating the new potential at a belief amounts to evaluating the old one after redistributing the mass on column~$1$ according to~$\lambda$. This only raises the opponent's action, so the greatest nominal row response can only increase. The old potential comparison at the new belief thus implies the required comparison at the original belief. This proves the normalization.

\paragraph{Eliminating the potential entries.}
Set~$p=(5,0,0,6)$ and~$q=(11,15,0)$. The vectors of weighted payoffs are~$Gp=(0,0,-46)^{\mathsf T}$ and~$Hq=(0,39,39,-53)^{\mathsf T}$, treating beliefs as column vectors. At~$p$ some row of index at least~$1$ must maximize the potential. Column~$3$ is optimal for~$H$ at~$(6,0,5)$, so~$C_{30}(6,0,5)\ge0$. The identity
\begin{equation*}
 R_{20}(p)+C_{30}(6,0,5)=11(V_{23}-V_{00})<0
\end{equation*}
excludes row~$2$, forcing~$R_{10}(p)\ge0$. At~$q$, either~$C_{21}(q)\ge0$ or~$C_{31}(q)\ge0$, since a potential maximizer must have column index at least~$2$.

The remaining dot products in~\eqref{eq:two} are as follows, with payoff vectors written horizontally.
\begin{equation*}
\begin{array}{r|r@{\qquad}r|r}
 p'&Gp'&q'&Hq'\\ \hline
 (3,32,5,68)&(0,638,639)&(49,0,35)&(0,91,-189,98)\\
 (6,29,0,72)&(0,716,717)&(11,9,5)&(0,52,51,55)\\
 &&(60,47,3)&(0,2,-342,-755)\\
 &&(7,0,5)&(0,13,-27,14)\\
 &&(42,0,30)&(0,78,-162,84)\\
 &&(53,44,1)&(0,1,-297,-694)
\end{array}
\end{equation*}
Thus each auxiliary~$R_{21}$ and~$C_{3s}$ below is nonnegative by~\eqref{eq:smp}, and the two~$C_{10}$ terms are nonnegative by the normalization.

If~$C_{21}(q)\ge0$, expand the following sum and cancel equal terms to obtain
\begin{align*}
 0&\le C_{21}(q)+10R_{10}(p)+R_{21}(3,32,5,68)\\
  &\qquad +C_{31}(49,0,35)+C_{32}(11,9,5)+C_{10}(60,47,3)\\
  &= V_{12}+V_{13}+108V_{23}-110V_{00}<0\,.
\end{align*}
If~$C_{31}(q)\ge0$, the corresponding identity is
\begin{align*}
 0&\le C_{31}(q)+10R_{10}(p)+R_{21}(6,29,0,72)\\
  &\qquad +C_{30}(7,0,5)+C_{31}(42,0,30)+C_{10}(53,44,1)\\
  &= 3V_{13}+107V_{23}-110V_{00}<0\,.
\end{align*}
The last inequality in each case uses the strict maximum at the origin. Both alternatives are impossible.

\subsection{An open set and approximate robustness}
Let~$g$ denote~\eqref{eq:two}. Set~$s=10^{-3}$ and~$g_i^+(a)=g_i(a)+sa_i$. Consider any game~$f$ on the same ordered action sets with~$\|f-g^+\|_\infty<s/4$, taking the maximum over players and profiles. The tilt preserves the adjacent cross differences of~$g$, which are at least one. The further perturbation changes each by less than~$s$, so increasing differences remain strict.

Since~$\|f-g\|_\infty\le3s+s/4$ and the coefficients on each path sum to at most~$61+73=134$, the absolute change in the score is at most
\begin{equation*}
 2(3s+s/4)\cdot134=0.871<1\,.
\end{equation*}
Every score in~\eqref{eq:scores} thus remains strictly negative. Rescaling the coefficients yields~\eqref{eq:dual} for~$f$, so the origin remains strictly robust.

For each player and belief, let~$k$ be the greatest best response in~$g$. Relative to any lower action~$h$, the expected gain from~$k$ increases in~$f$ by at least~$s(k-h)-2(s/4)\ge s/2$. Consequently,
\begin{equation*}
 \min\br_i^{f_i}(p;A_i)\ge\max\br_i^{g_i}(p;A_i)\,.
\end{equation*}
Even an ordinary monotone potential for the origin in~$f$ would have a unique maximum there and its greatest best response would weakly exceed the left side~\cite[Definition~3]{MOT23}. Such a function would be a strict monotone potential for the origin in~$g$, a contradiction. This completes the proof of Theorem~\ref{thm:two}. \hfill$\square$

This open ball also answers the approximation question in~\cite[Theorem~3 and p.~13]{OT26}. Approximate robustness allows an arbitrarily small positive bound on interim deviation gains in the equilibria used for Kajii--Morris robustness. The origin is strictly robust in~$g^+$ itself, hence robust and approximately robust there. Taking~$g^+$ as the nearby game at every radius verifies conditions~(2) and~(3) of that theorem, and approximate robustness gives~(1). Condition~(4) fails since no game in the ball has the origin as an SMP maximizer. Thus the four conditions cease to be equivalent when extended to games with more actions.

\subsection{What pooling loses}\label{sec:pool}
The same game shows why we condition on entire lists in~\eqref{eq:path}. Write~$R_k,C_k$ for moves to~$k$ by the row and column players. Give the following paths to~$(2,3)$ the indicated weights divided by~$108$.
\begin{equation*}
\begin{array}{lr@{\qquad}lr}
 R_1R_2C_1C_3 &3 &R_1C_1C_2C_3R_2 &9\\
 R_1C_1R_2C_3 &32 &C_1C_2C_3R_1R_2 &10\\
 R_1C_1C_2R_2C_3 &5 &C_1C_3R_1R_2 &49
\end{array}
\end{equation*}
For each transition to~$k$, the unnormalized pooled gains in~\eqref{eq:edge} against~$0,\ldots,k-1$, in that order, are
\begin{equation*}
\begin{array}{c|c@{\qquad}c|c}
 R:0\to1 &(4) & C:0\to1 &(1)\\
 R:1\to2 &(639,1) & C:1\to2 &(42,4)\\
 C:1\to3 &(98,7,287) & C:2\to3 &(83,25,11)
\end{array}
\end{equation*}
Every used transition passes strictly. The column player's move from~$0$ to~$1$ has pooled gain~$1$, but splitting by the column player's list gives
\begin{align*}
 123&\colon\quad 5\cdot7+9\cdot7-10\cdot6=38\,,\\
 13&\colon\quad 3\cdot11+32\cdot7-49\cdot6=-37\,.
\end{align*}
Pooling conceals the loss on list~$13$. By~\eqref{eq:scores}, no other law can satisfy all the full-list comparisons either.

\paragraph{An implication for information design.}
Morris, Oyama and Takahashi~\cite[Section~6.3]{MOT24} suggest that averaging incentives by transition may lose information needed for implementation at the smallest equilibrium. Consider two states. With probability~$1-\gamma$ payoffs are given by~\eqref{eq:two}. With probability~$0<\gamma<1/152$ each player's payoff equals that player's own action. The top profile~$(2,3)$ is a strict equilibrium in both states, and the top actions are strictly dominant in the second state.

Draw the displayed path independently of the state. The resulting ordered outcome satisfies strict sequential obedience as defined in~\cite[Supplemental Appendix~B.2.2, (B.6)]{MOT24}. For a transition~$a\to k$ that condition tests only~$a\le h<k$. Our table gives strictly positive gains for all~$0\le h<k$ in the first state, and each gain is positive in the second. The paths include intermediate actions, so the special case of direct jumps from bottom to top in that appendix does not apply.

Nevertheless, for every countable signal structure with this prior, the smallest equilibrium satisfies
\begin{equation}\label{eq:implementation}
 \Pr(a\ne\bzero)\le152\gamma<1\,.
\end{equation}
To prove this, iterate the least best response from the bottom under the actual state-dependent payoffs. The increasing sequence converges to a pure equilibrium by dominated convergence. It is the smallest equilibrium because induction bounds every iterate by every action in the support of any equilibrium, using increasing differences. Record the strict moves as in Section~\ref{sec:bounds}, and score them with the coefficients of Section~\ref{sec:scores} evaluated at the realized state. Give the empty path score zero.

Conditional on a player's signal, its list and move rounds are fixed. At each move, optimality against the preceding round gives a nonnegative conditional expected gain over each lower action. Ordering simultaneous moves can only raise these gains. Thus the expected score is nonnegative. In the first state each nonempty path scores at most~$-1$. In the second state each difference is~$k-h$, so the maximum contribution of the row player is~$61$ and that of the column player is~$90$. With~$q=\Pr(a\ne\bzero)$, the joint probability of the first state and a nonempty path is at least~$q-\gamma$. Hence
\begin{equation*}
 0\le\E S\le-(q-\gamma)+151\gamma=-q+152\gamma\,.
\end{equation*}
This proves~\eqref{eq:implementation}. In particular, for fixed~$\gamma$ in the given range, the probability of the top profile at the smallest equilibrium is bounded uniformly away from one.

\section{Classification by action-set sizes}\label{sec:sizes}
Call a player \emph{active} if the player has at least two actions. A vector of action-set sizes has the \emph{universal property} if, in every supermodular game of those sizes with the given orders, strict robustness and SMP maximization are equivalent for every pure target.

\begin{corollary}\label{cor:size}
The universal property holds if and only if at least one of the following conditions holds.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
 \item At most one player is active.
 \item Every active player has at most three actions.
 \item Exactly two players are active and at least one is binary.
\end{enumerate}
Thus any counterexample requires a player with at least four actions. Up to permutation, the smallest two-player counterexample has size~$3\times4$.
\end{corollary}
\begin{proof}
Players with a single action add no moves to the path tests and no restrictions on the potential. With no active player the claim is immediate. With one active player both tests are infeasible exactly when the target is the unique best action. Indeed, a tie or improvement on either side gives a feasible one-step jump to the greatest best response in that side's order. Under unique optimality the active player's payoff supplies a potential. The other positive cases follow from Theorem~\ref{thm:three} and Proposition~\ref{prop:binary}.

Any remaining vector with two active players contains the dimensions~$3\times4$. With three or more active players it contains~$4\times2\times2$. Start with the corresponding counterexample at the origin. Give each additional player payoff~$-a_i$ and let the original players ignore the additional players. To enlarge an original chain, insert all new actions strictly between the original actions~$0$ and~$1$. Let~$\pi_i$ fix the original actions and send each inserted action to~$0$. Write~$\pi(a)$ for the projected profile of the original players. For each original player set
\begin{equation*}
 \widetilde g_i(a)=g_i(\pi(a))-\ind_{\{a_i\text{ is inserted}\}}\,.
\end{equation*}
Each projection is nondecreasing. For two ordered own actions the projected actions either coincide or retain their order, and the penalty is independent of the opponents. Increasing differences therefore persist.

Every inserted action loses exactly one to~$0$. Every positive action of an additional player also loses to~$0$. Comparison with~$0$ in~\eqref{eq:path} rules out any such move with positive probability. A feasible upward law would thus restrict to a feasible law for the original game. The downward path space is empty, so Theorem~\ref{thm:path} gives strict robustness in the enlarged game.

Finally, restrict any proposed strict monotone potential to the original grid with the additional players at zero. The origin remains its unique maximum. For a belief supported on this grid, the greatest nominal best response is unchanged. If it is positive, every action weakly above it is original, so a maximizing potential response at least that high survives restriction. If it is zero, the comparison is automatic. This would give a strict monotone potential for the original example, a contradiction.
\end{proof}

\paragraph{Computational verification.}
The accompanying script \texttt{verify\_robustness.py} uses exact arithmetic in the Python standard library. It checks the label inequalities, beliefs and elimination in Section~\ref{sec:star}, reproduces~\eqref{eq:scores} by both dynamic programming and enumeration of all~$85$ nonempty paths, and verifies the best responses, cancellation identities, pooled gains and perturbation bounds in Section~\ref{sec:two}.

\printbibliography
\end{document}